\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\pdftrailerid{}\pdfinfoomitdate=1
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[unicode,breaklinks,hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={Reproduction and proof composition for an all-time Aluthge bound},pdfauthor={Robert Barritz},pdfsubject={Verification report; Preprint Version 1; 5 November 2026; provisional candidate status}}
\newtheorem{proposition}{Proposition}[section]

\numberwithin{equation}{section}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\kn}[1]{\norm{#1}_{K^{-1}}}
\newcommand{\Zref}{Z_{\mathrm{ref}}}
\newcommand{\suppname}{\nolinkurl{ALUTHGE_VERIFICATION_REPORT_SUPPORT_VERSION_1.zip}}
\PaperTitle{Reproduction and proof composition for an all-time Aluthge bound}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{5 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We report a separate numerical reproduction and proof composition for an
existing candidate all-time Aluthge bound. The fixed problem starts from an
unjoined three-block seed of sizes $(1,1,2)$ and adds two independently varying
positive joins in
$[255/32768,257/32768]$. A new integer/dyadic implementation encloses every
center comparison at the $65\,409$ integer times from $128$ through $65\,536$
and the correctly shifted tail entry. A separate exact coefficient calculation
and interval series calculation reproduce the local remainder bounds over
$512$ closed chart boxes. Exact rational consumers check the numerical
composition. We explain how a coarse first-exit induction establishes chart
membership before sharper estimates are used, and how positive-definite order
and reference non-expansion transfer the center bound to the full rectangle.
The scientific assertion remains the previously published provisional bound
$526607/2125000<1/4$; the contribution is additional reproducible evidence and
an explicit account of its proof interfaces.
\end{abstract}
\PaperAssuranceStatus{The all-time bound remains a provisional candidate,
conditional on the numerical enclosure arguments and the stated analytic
bridges. The finite and chart computations have been separately implemented,
and exact arithmetic checks support their composition. The record is not a
complete formal verification: code, runtime and standard analytic facts remain
trusted. Claude supplied substantive AI review and same-code numerical regeneration
in a second environment. That review inherited project memory and was not a
fresh-context audit. A later ChatGPT review reconstructed the conditional proof,
regenerated both numerical premises and performed selected independent checks.
No human mathematical examination of this report is recorded. These remaining assurance limits prevent treating the result as
established.}

\section{Purpose and strategy}
The input-box note \cite{Box} gives an explicit error allowance for a continuum
of initial matrices at every future integer observation time. Its center
dependency \cite{Center} combines a finite orbit calculation with a chart-based
tail argument. Here only its definitions and numerical premise contracts are
used; the finite-window, shifted-entry and chart contracts are reproduced below. A saved successful receipt is useful only if its exact domain,
normalization, error control and analytic use can be inspected.

This report supplies separately implemented numerical evidence for those
interfaces and a consolidated proof handoff. The mathematical bound, input
rectangle, gauge and candidate status agree with \cite{Box}. The nine published
papers in the investigation remain frozen. This is a verification report,
rather than another assertion of the same theorem as a new result.

The main obstacle in the proof composition is a possible circular use of the
tail chart. Local remainders are valid inside that chart, but chart membership
must itself be proved. The argument first uses coarse ratio envelopes and a
coarse logarithmic error bound to exclude a first exit. Only afterward does it
retain the sharper forcing coefficient and instantaneous higher-entry bounds.
The final passage to all inputs uses an exact positive-definite lift; it does
not accumulate a Lipschitz error over time or test a mesh of initial matrices.

The tail mechanism is non-expansion of the logarithmic Lotka--Volterra (log-LV) flow in the $K^{-1}$
metric. The ratio envelopes decay as $q^{-1/2}$, so the squared higher-entry
norm is $O(q^{-1})$. Its contribution to a one-step defect is therefore
summable, as are the $q^{-3/2}$ and $q^{-2}$ remainders; no waiting-time
growth factor is introduced.

The intended reader knows positive-definite matrices, Loewner order,
Cholesky factors, matrix norms, finite-dimensional ODEs and the inclusion
meaning of interval arithmetic. Sections~\ref{sec:claim}--\ref{sec:local}
specify the statement and numerical contracts. Sections~\ref{sec:exit}
and~\ref{sec:sharp} explain the all-time center argument;
Section~\ref{sec:box} treats the rectangle. Execution details and exact
identities belong to the directly linked software/data support.

\section{The unchanged assertion and the numerical handoff}\label{sec:claim}
For a real strictly upper triangular matrix define
\begin{equation}\label{eq:map}
 \mathcal T(N)=RNR^{-1},\qquad
 R^TR=((I+N)^T(I+N))^{1/2},
\end{equation}
where $R$ is upper triangular with positive diagonal. This is the moving
triangular representative of ordinary half-Aluthge iteration. Invertibility
of $I+N$ makes the map well defined. Indeed, for $A=I+N$, write
$P=(A^TA)^{1/2}=R^TR$ and $R=VP^{1/2}$ with $V$ orthogonal. Then
$RAR^{-1}=V\Delta(A)V^T$, where $\Delta(A)=P^{1/2}AP^{-1/2}$ is the
ordinary half-Aluthge transform \cite{Aluthge}. Orthogonal equivariance and
induction give the claimed moving representative. Put
\[
 N_0(u,v)=
 \begin{pmatrix}0&u&0&0\\0&0&v&0\\0&0&0&1\\0&0&0&0\end{pmatrix},
 \quad N_m(u,v)=\mathcal T^m(N_0(u,v)),\quad
 \mathcal B=[255/32768,257/32768]^2.
\]
The center has $u=v=\delta=1/128$ and is denoted by a superscript $c$.

Let
\[
 K=\begin{pmatrix}1&-1/2&0\\-1/2&1&-1/2\\0&-1/2&1\end{pmatrix},
 \quad
 K^{-1}=\begin{pmatrix}3/2&1&1/2\\1&2&1\\1/2&1&3/2\end{pmatrix}.
\]
The reference has bidiagonal first links $2\sqrt{z_i(\tau;u,v)}$, with
zero higher entries, where the positive entire solution satisfies
\begin{equation}\label{eq:ref}
 z_i'=z_i(1-(Kz)_i),\qquad
 z_1\sim (u^2/4)e^\tau,\quad
 z_2\sim(v^2/8)e^{3\tau/2},\quad z_3\longrightarrow1
 \quad(\tau\longrightarrow-\infty).
\end{equation}
Its construction and positive-class uniqueness are recalled in
Section~\ref{sec:reference}.

\begin{proposition}[Unchanged candidate assertion, IB-T1]\label{prop:claim}
With the finite and local numerical premises below and their stated enclosure
contracts, the written analytic argument gives, for every $(u,v)\in\mathcal B$
and every integer $m\ge128$,
\[
 \norm{\sqrt m\,N_m(u,v)-\Zref(\log m;u,v)}_F
 \le \frac{526607}{2125000}<\frac14 .
\]
\end{proposition}
This is the scope of \cite[Theorem 2.1]{Box}. The comparison is in
\eqref{eq:map}; no assertion for larger rectangles, other block sizes or
complex phases is added.

The finite and chart records now have the following independently inspectable
roles. Their numerical provenance remains part of the trust base.
\begin{enumerate}
\item \textbf{Finite window.} With $M=65536$, all $65409$ integer observations
$128\le m\le M$ have center error below $341/10000$. The full operand consumer
checks each reported norm enclosure and the exact coverage.
\item \textbf{Shifted entry.} Put $Q=M+1=65537$ and
$Z_Q=\sqrt Q\,N_M^c$. At reference time $\log Q$, its logarithmic first-link
distance is at most $1/8000$, its pair-ratio sum at most $93/25000$, and its
absolute third ratio is below $1/400000$. Its actual first links are strictly
inside the chart below. The true reference normalized squared links
$z_i=(\mathrm{link}_i/2)^2=e^{U_i}$ lie in
\[
 [2,21/10]\times[14/5,29/10]\times[11/5,23/10].
\]
These are endpoint checks on enclosures, not rounded decimal tests.
The finite reproduction uses $256$-bit dyadic arithmetic and a reference
Taylor method of order $18$ with step $1/16$. Its largest certified error
upper endpoint is approximately $0.034092557863514$, at $m=128$; the margin
below $341/10000$ exceeds $7.4\cdot10^{-6}$. At entry,
$s_Q\approx0.003718964089477$, about $1.04\cdot10^{-6}$ below $93/25000$.
These thin numerical margins are separate from the looser center allowance
$109/1000$ used in the proof. Exact rational endpoints are in the receipts.
\item \textbf{Whole chart.} The exact local identities and remainders hold on
the entire closed chart in \eqref{eq:chart}, at every real
$0\le t\le1/256$. All $512$ incoming first-link subboxes are covered with the
full ratio intervals on each. The targets remain
$C_R=11/5$, $C_s=5/2$, $C_c=1/15$; their residuals are collected in
\eqref{eq:local-contracts}.
\end{enumerate}

\section{How the computations support the local contracts}\label{sec:local}
For $q=m+1$ write $Z_q=\sqrt q\,N_{q-1}^c$ and let its first links be
$(x,y,z)$. Define
\[
 Z_{13}=axy,\quad Z_{24}=byz,\quad Z_{14}=\chi xyz,\quad s=|a|+|b|.
\]
The chart is
\begin{equation}\label{eq:chart}
 \frac52\le x,z\le\frac{15}4,\quad 3\le y\le\frac{17}4,\quad
 |a|,|b|\le\frac1{100},\quad |\chi|\le\frac1{1000},
 \quad 0\le t\le\frac1{256}.
\end{equation}
The parameters are incoming coordinates. The local map at $t=q^{-1/2}$ is
\[
 Z^+=\sqrt{1+t^2}\,C(t)ZC(t)^{-1},\qquad
 C(t)^TC(t)=((I+tZ)^T(I+tZ))^{1/2}.
\]
Triangularity gives the exact first-link formula
$W_{i,i+1}=x_i C_{ii}/C_{i+1,i+1}$ for $W=CZC^{-1}$. Products telescope, so
the higher ratio for $i<j$ is
\[
 (1+t^2)^{-(j-i-1)/2}
 \frac{W_{ij}C_{jj}}{C_{ii}\prod_{i\le h<j}x_h}.
\]
The log squared-link increment is
\[
 g_i(t)=\log(1+t^2)+2(\log C_{ii}-\log C_{i+1,i+1}).
\]

\clearpage
Write $g=(g_1,g_2,g_3)$ for this increment vector and, only when denoting a
Taylor coefficient, write $g_{[2]}$ for its quadratic coefficient. This avoids
confusing the vector coefficient with the second component. Let
$(a^+,b^+,\chi^+)$ be the ratios of $Z^+$ defined by the same path divisions
as the incoming ratios. The three contracts, on the entire closed chart
\eqref{eq:chart} and for every real $0\le t\le1/256$, are
\begin{equation}\label{eq:local-contracts}
\begin{aligned}
 \kn{g(t)-t^2g_{[2]}}&\le \frac{11}{5}t^3,\\
 |a^+-a-t^2F_a|+|b^+-b-t^2F_b|&\le\frac52t^3,\\
 |\chi^+-\chi-t^2F_\chi|&\le\frac1{15}t^3.
\end{aligned}
\end{equation}
Here $\kn v=(v^TK^{-1}v)^{1/2}$, and $F_a,F_b,F_\chi$ are the quadratic
ratio fields displayed in Section~\ref{sec:exit}. The pair bound is a sum,
not a separate allowance for each ratio. The support notes' third-ratio
symbol $c$ denotes this paper's $\chi$. At $t=0$ the bounds use the exact
low-order cancellations and their continuous normalized limits.

\subsection{Exact collection and interval coverage}
The new exact polynomial implementation uses integer numerators over a common
denominator and packed monomial exponents. Closed noncommutative binomial
words give root coefficients through degree four; $WC=CZ$ computes
conjugation directly, without an inverse matrix series.
All $30$ low-order coefficient arrays, containing $227$ nonzero rational
terms, match the retained artifact after new generation. The constant and
linear defects vanish, the quadratic fields below agree, and the pure
bidiagonal cubic sources of the ratio coordinates $(a,b,\chi)$ are
\[
 \bigl((x^2+y^2-z^2)/16,\;(-x^2+y^2+z^2)/16,\;0\bigr).
\]

Higher coefficients through degree $32$ use a new outward dyadic interval
recurrence. If $H=C^TC$, then $H^2=I+t(Z+Z^T)+t^2Z^TZ$ determines each
$H_k$, and the triangular projection of
$H_k-\sum_{1\le j<k}C_j^TC_{k-j}$ determines $C_k$.
The direct equation $WC=CZ$ determines $W_k$. Scalar reciprocals, derivatives
of logarithms and series convolution determine $g$ and the ratios.
Positive incoming path lower bounds justify every path division.
The collected degree-three and degree-four polynomials replace their
uncollected interval expressions before evaluation.

Eight equal closed intervals for each first link produce $8^3=512$ boxes.
Together with the full signed ratio intervals, their union is exactly the
declared real chart; common boundaries are harmless for upper bounds.
The Fraction consumer independently evaluates all $6144$ degree-three/four
polynomial interval bounds. It also recomposes all $92160$ coefficient caps,
tails, pair/metric bounds and maxima. It does not independently regenerate
every high-degree matrix coefficient; their origin relies on the recurrence,
enclosure argument and implementation.

\subsection{A uniform complex-circle remainder}
On the chart, $\norm Z_F<7$. For complex $|t|\le r_0=1/56$,
$E=t(Z+Z^T)+t^2Z^TZ$ has norm at most $17/64$. The binomial coefficients
of the root have absolute value at most $1/2$ after the constant term, hence
\[
 \norm{H-I}_F\le\frac{17}{94}.
\]
For symmetric $S$, the map $\operatorname{up}(S)$ retaining the strict upper
part and half the diagonal has Frobenius norm at most $\norm S_F$. On the
upper triangular ball $\norm\Delta_F\le1/4$, the map
\[
 \Delta\longmapsto\operatorname{up}(H-I-\Delta^T\Delta)
\]
has image norm at most $183/752<1/4$ and Lipschitz constant at most $1/2$.
Its uniformly convergent analytic iteration supplies the holomorphic
Cholesky branch $C=I+\Delta$, with positive real diagonal on the real interval.
No complex Hermitian Cholesky factor is assumed.

Neumann and logarithm bounds now give
$\norm C_2\le5/4$, $\norm{C^{-1}}_2\le4/3$ and
$|\log C_{ii}|\le1/3$. Thus $|g_i|\le4/3+1/3135<3/2$.
The ratio formula, its positive path denominator, and
$|(1+t^2)^{-\alpha}|<2$ for the needed exponents give absolute bound $12$
for each ratio. Cauchy's coefficient estimate supplies caps $B_0/r_0^k$,
where $B_0=3/2$ or $12$. The normalized tail beyond degree $32$ is
\[
 \frac{B_0(7/32)^{33}}{(1-7/32)(1/256)^3}.
\]
The finite caps, multiplied by $(1/256)^{k-3}$ for $k\ge3$, cover every
smaller $t$, including the continuous normalized limit at zero.
The reproduced strict rational coarsenings are
\[
 C_R^{\rm calc}<2.144<11/5,\quad
 C_s^{\rm calc}<2.446<5/2,\quad C_c^{\rm calc}<0.063<1/15.
\]
These conservative upper bounds are evidence for the original targets.
The exact recurrences, interval inclusion and aggregation are explained in
\nolinkurl{software_data/premises/chart/proof/COEFFICIENT_SOUNDNESS.md},
under ``Exact local map and normalization,'' ``Higher coefficient enclosure''
and ``Coefficient assembly and what its consumer proves.'' The complete
circle argument is in
\nolinkurl{software_data/premises/chart/proof/ANALYTIC_MAJORANT.md},
``A rational complex-circle majorant.'' These are mathematical notes in the
support archive, not implementation instructions.

\section{Coarse first-exit closure}\label{sec:exit}
Let $U_q=\log((x^2,y^2,z^2)/4)$,
$e_q=\kn{U_q-\log z^c(\log q)}$, and $\Gamma_q^2=\norm{Z_{q,\mathrm{hi}}}_F^2$.
The exact quadratic ratio fields are
\begin{align*}
 F_a&=-(1/2+(x^2+y^2)/8)a+z^2b/8-y^2z^2b\chi/8,\\
 F_b&=x^2a/8-(1/2+(y^2+z^2)/8)b-x^2y^2a\chi/8,\\
 F_\chi&=-(1+(x^2+z^2)/8)\chi-y^2ab/4
             -\chi(x^2y^2a^2+y^2z^2b^2)/8 .
\end{align*}
All Euler diagonal magnitudes are below $5$, so their factors are positive
for $q\ge Q$. The pair column bound is less than $-3/2$; the third diagonal
magnitude is at least $41/16>5/2$, and $y^2|ab|/4\le(289/256)s^2<(6/5)s^2$.
The local remainders therefore give
\begin{align}
 s_{q+1}&\le(1-3/(2q))s_q+(5/2)q^{-3/2},\label{eq:ratios}\\
 |\chi_{q+1}|&\le(1-5/(2q))|\chi_q|+(6/5)s_q^2/q+(1/15)q^{-3/2}.\label{eq:chi}
\end{align}
Positivity is used before absolute values are taken.

\subsection{Local flow comparison without a next-chart assumption}
The exact log field has $g_{[2]}=f(U_q)+\phi$, $f(U)=\mathbf1-Ke^U$, where
\[
 \phi=(-E_{13}-E_{14}+E_{24},-E_{13}-E_{24},
                      E_{13}-E_{24}-E_{14})/8,\quad E_{ij}=Z_{ij}^2.
\]
Each coefficient column has $K^{-1}$ norm $1/4$, so
$\kn\phi\le \Gamma_q^2/4$. On the raw chart $\kn{g_{[2]}}<24$.

Put $h_q=\log(1+1/q)$ and let $\Psi_h$ be the exact log-LV flow. Its
initial normalized squared links $z_i=e^{U_i}$ lie in the larger invariant box
$0<z_1\le9/2$, $0<z_2\le6$, $0<z_3\le9/2$.
There the bounds on $z'$ are $(18,33,18)$. Since $U''=-Kz'$ and $K<2I$, we have
$\kn{U''}^2=z'^TKz'<2(18^2+33^2+18^2)<60^2$. The retained flow allowance
$45h_q^2$ is conservative: the displayed second-derivative bound already
gives $30h_q^2$. We keep $45$ to preserve the existing allowance. The split
\[
 q^{-1}g_{[2]}-h_qf(U_q)=(q^{-1}-h_q)g_{[2]}+h_q\phi
\]
and $0\le q^{-1}-h_q\le1/(2q^2)$ yield
\begin{equation}\label{eq:defect}
 \kn{U_{q+1}-\Psi_{h_q}(U_q)}
 \le \frac{h_q}{4}\Gamma_q^2+\frac{11}5q^{-3/2}+57q^{-2}.
\end{equation}
Here $57=24/2+45$. The quarter forcing is separate from these remainders.
The flow estimate requires only the incoming chart and the larger invariant
flow box, not that the discrete next point is in its chart.

\subsection{The simultaneous induction}
Use the coarse envelopes
\[
 s_q\le A_s/\sqrt q,\qquad |\chi_q|\le B_\chi/\sqrt q+D_\chi/q,\qquad
 A_s=5/2,\ B_\chi=1/30,\ D_\chi=5 .
\]
They start from the entry data. The coefficient balances are
\[
 (3/2-1/2)A_s=5/2,\qquad (5/2-1/2)B_\chi=1/15,\qquad
 (5/2-1)D_\chi=(6/5)A_s^2.
\]
For example, the incoming pair bound gives
$s_{q+1}\le A_s q^{-1/2}(1-1/(2q))\le A_s(q+1)^{-1/2}$.
These balances in
\eqref{eq:ratios}--\eqref{eq:chi} and the identities, for $0\le x\le1$,
\[
 1-(1-x/2)^2(1+x)=x^2(3-x)/4,\qquad
 1-(1-x)(1+x)=x^2
\]
prove the envelopes inductively. These are general inequalities, not selected
time tests. The envelopes lie strictly inside the outer ratio bounds.

With $p=255/16$ and $p_3=3825/64$,
\[
 \Gamma_q^2\le L/q+J/q^2,\quad
 L=p^2A_s^2+2p_3^2B_\chi^2=\frac{13070025}{8192},\quad
 J=2p_3^2D_\chi^2=\frac{365765625}{2048}.
\]
For two positive log-LV flows,
\[
 \frac12\frac d{d\tau}\kn{U-V}^2
 =-\sum_i(U_i-V_i)(e^{U_i}-e^{V_i})\le0.
\]
Weaken the quarter in \eqref{eq:defect} to one for this bootstrap. Summing
over preceding chart points, using the decreasing-function tail integrals
from $M=Q-1$, gives
\begin{equation}\label{eq:coarse}
 e_q\le E_{\rm coarse}:=\frac1{1000}+\frac LM+\frac J{2M^2}
                    +\frac{22}{5\cdot256}+\frac{57}M<\frac1{20}.
\end{equation}
The reference entry box gives positive logarithmic rates
$(3/10,1/5,1/10)$. Its cooperative variational equation preserves
nonnegative derivatives, so the reference stays above $(2,14/5,11/5)$ and
below its invariant core $(3,4,3)=K^{-1}\mathbf1$. The off-diagonal
Jacobian entries of this LV field are nonnegative. Thus cooperative comparison
preserves order with that equilibrium, and its Metzler variational equation
preserves $z'\ge0$; see \cite[Section 3.1, Theorem 3.2, Corollary 3.4 and the adjacent
variational-equation discussion]{HirschSmith}.

Suppose the actual points through $q$ are in the chart.
Equations~\eqref{eq:ratios}--\eqref{eq:chi} and \eqref{eq:coarse} then bound the next ratios
and log distance using only those preceding points. Since
$|\theta_i|\le\sqrt{K_{ii}}\kn\theta=\kn\theta$
by dual Cauchy--Schwarz and $K_{ii}=1$, the next first links lie strictly within the chart
by the rational inequalities
\[
 4(2,14/5,11/5)(39/40)^2>(5/2,3,5/2)^2,\quad
 4(3,4,3)(40/39)^2<(15/4,17/4,15/4)^2 .
\]
We used $e^{-1/40}\ge39/40$ and $e^{1/40}\le40/39$.
The next ratios are also strictly inside and the time condition improves.
The verified base at $Q$ therefore excludes a first exit. The sharper bounds
in the next section have not been used to obtain chart membership.

\section{The refined center allowance and the time shift}\label{sec:sharp}
On the now established chart, put
$P(k,q)=\prod_{j=k}^{q-1}(1-3/(2j))$, with $P(q,q)=1$.
Taking logarithms and using $\log(1-x)\le-x$ and
$\sum_{j=k}^{q-1}j^{-1}\ge\log(q/k)$ gives
$P(k,q)\le(k/q)^{3/2}$. A source added at step $k$ is propagated
by $P(k+1,q)$, so variation of constants gives
\[
 s_q\le(Q/q)^{3/2}s_Q+
 \frac52\sum_{k=Q}^{q-1}\bigl((k+1)/q\bigr)^{3/2}k^{-3/2}.
\]
Using
$(1+x)^{3/2}\le1+2x$ on $[0,1]$ gives, for $X=q/Q$,
\[
 s_q\le Q^{-1/2}(A_pX^{-1/2}-B_pX^{-3/2}),\quad
 A_p=\tfrac52(1+2/Q),\quad
 B_p=A_p-\tfrac{93}{25000}\tfrac{131073}{512}>0.
\]
The rational number $131073/512$ is above $\sqrt Q$, and $3B_p>A_p$.
Differentiation gives the maximum at $X=3B_p/A_p$; its square is
$4A_p^3/(27B_p)$. Exact arithmetic yields
\[
 s_q^2\le\frac{4A_p^3}{27B_pM}<(3/625)^2.
\]
The entry for $\chi$ and
\[
 (6/5)(3/625)^2+1/(15\cdot256)<(5/2)/8192
\]
preserve $|\chi_q|\le1/8192$. Thus
\[
 \Gamma_q^2\le \Gamma_*^2:=(p\,3/625)^2+(p_3/8192)^2 .
\]
This constant estimate is for instantaneous Frobenius conversion. The separate
decaying $L/q+J/q^2$ estimate is retained when summing forcing.

Using the quarter in \eqref{eq:defect},
\[
 e_q\le E_*:=\frac1{8000}+\frac L{4M}+\frac J{8M^2}
                    +\frac{22}{5\cdot256}+\frac{57}M<\frac1{20}.
\]
The link-map derivative is at most $17/8$ along the relevant log segment,
and $K<2I$. First-link and higher-coordinate errors are orthogonal, giving
a shifted-time error at most
$\sqrt{(289/32)E_*^2+\Gamma_*^2}$.
The requested time is $m=q-1$: scaling costs at most $7/(2m)$, and reference
time conversion is bounded by the deliberately loose retained $175/m$
allowance. On the reference core every log rate has absolute value at most
$4$, so $\norm{\Zref'}_F^2\le16(3+4+3)=160$ and
$\norm{\Zref'}_F\le2\sqrt{40}<14<175$; also $\log(q/m)\le1/m$.
Their sum is below $179/M$. The exact check
\[
 (289/32)E_*^2+\Gamma_*^2<(109/1000-179/M)^2,\qquad109/1000>179/M
\]
proves the center allowance $C_0=109/1000$ for $m\ge M$.
The finite window covers all remaining integers $128\le m\le M$.

\section{Transfer to the complete rectangle}\label{sec:box}
\subsection{The positive entire reference}\label{sec:reference}
For clarity, here is the construction from \cite[Section 4]{Box}.
Put $\varepsilon_1=(u^2/4)e^\tau$ and
$\varepsilon_2=(v^2/8)e^{3\tau/2}$. Start at a finite early cutoff $T$
from $(\varepsilon_1(T),\varepsilon_2(T),1)$.
Positivity and the invariant upper box with corner $(3,4,3)$ give forward
existence. On the early interval bootstrap
$z_1\le2\varepsilon_1$, $z_2\le2\varepsilon_2$ and
$0\le z_3-1\le\varepsilon_2$. The third equation's convolution improves
the last bound to $\varepsilon_2/2$; integration of the first two log
equations gives the uniform brackets
\[
 \varepsilon_1 e^{-2\varepsilon_1}\le z_1
       \le\varepsilon_1 e^{2\varepsilon_2/3},\qquad
 \varepsilon_2 e^{-4\varepsilon_2/3}\le z_2
       \le\varepsilon_2 e^{\varepsilon_1+\varepsilon_2/3}.
\]
At $\tau_s=-20\log2$ the largest joins give
$\varepsilon_1<2^{-35}$, $\varepsilon_2<2^{-46}$, so these bounds improve
the bootstrap. They persist as $T\to-\infty$. Compactness on bounded time
intervals and a diagonal subsequence give a positive entire solution with
the stated entrance. Two such solutions have past log-ratio tending to zero;
the non-expansion identity in Section~\ref{sec:exit} then makes them identical.
This uses only the specified positive-class entrance, with no added decay
assumption.

\subsection{The discrete lift and its triangular gauge}

For the discrete transfer take $A_\star=I+N_0^c$,
$\alpha=u/\delta$, $\beta=v/\delta$ and
$\widehat S_0=\operatorname{diag}(\alpha\beta,\beta,1,1)$.
Normalize by the geometric mean of its smallest and largest diagonal entries.
With $r=256/255$, all resulting entries are in $[r^{-1},r]$ and conjugation
still gives $I+N_0(u,v)$. This covers mixed corners and the whole rectangle.

For $S_{m+1}=R_mS_m$, the exact lift is
\[
 G_m=S_m^TS_m,\qquad
 G_{m+1}=G_m\#(A_\star^TG_mA_\star).
\]
The positive geometric mean is
$A\#B=A^{1/2}(A^{-1/2}BA^{-1/2})^{1/2}A^{1/2}$.
Congruence invariance, joint order monotonicity and homogeneity
\cite{KuboAndo,LawsonLim} preserve the initial constants:
$r^{-2}G_m^c\preceq G_m\preceq r^2G_m^c$.
Both lifts use the same $A_\star$; no commutation of diagonal similarity with
the nonlinear Aluthge map is assumed. For
$D_m=S_m(S_m^c)^{-1}$ we obtain the following bounds. Both $S_m$ and
$S_m^c$ are products of upper triangular factors with positive diagonal;
therefore $D_m$ is upper triangular with positive diagonal as well:
\[
 r^{-2}I\preceq D_m^TD_m\preceq r^2I,\quad
 N_m(u,v)=D_mN_m^cD_m^{-1},\quad \norm{D_m^{-1}}_2\le r.
\]
Here is the short proof of the gauge bound from \cite[Lemma 3.2]{Box}.
Set $G=D_m^TD_m$ and let $R(t)$ be the positive upper Cholesky factor of
$I+t(G-I)$, $0\le t\le1$. Then $R(0)=I$, $R(1)=D_m$ and
$\norm R_2,\norm{R^{-1}}_2\le r$. With $X=R'R^{-1}$,
\[
 X+X^T=R^{-T}(G-I)R^{-1},\qquad
 X=\operatorname{up}\bigl(R^{-T}(G-I)R^{-1}\bigr).
\]
For symmetric $S$, $\norm{\operatorname{up}(S)}_F\le\norm S_F/\sqrt2$.
Also $\norm{G-I}_F\le2(r^2-1)$ in dimension four. Consequently
$\norm{R'}_F\le r^3\norm{G-I}_F/\sqrt2$; integration proves
\[
 \norm{D_m-I}_F\le\sqrt2\,r^3(r^2-1)<\eta=9/800.
\]
This needs the positive upper gauge; arbitrary orthogonal factors would not
satisfy the conclusion. The margin in the last inequality is less than
$0.1\%$, so this hypothesis and the factor $1/\sqrt2$ matter.
Since the center reference weighted shift has operator norm at most $4$,
the commutator bound is
\[
 \norm{\sqrt m(N_m(u,v)-N_m^c)}_F\le2\eta r(4+C_0).
\]

The past reference log-ratio is $(2\log\alpha,2\log\beta,0)$.
Non-expansion and $|\log\alpha|,|\log\beta|\le1/255$ give squared metric
distance at most $22/255^2$. The identity
\[
 \theta^T(6K^{-1}-\operatorname{diag}(3,4,3))\theta
 =\tfrac32(\theta_1-\theta_3)^2
   +\tfrac12(3\theta_1+4\theta_2+3\theta_3)^2
\]
bounds the link-map derivative along the log-reference segment.
The reference difference is at most $\sqrt{132}/255<23/500$.
Combining the three comparisons proves
\[
 C_0+2\eta r(4+C_0)+23/500
   =\frac{526607}{2125000}<\frac14,\qquad
 \text{margin}=\frac{4643}{2125000}.
\]
Continuum coverage comes from order and non-expansion, not a finite input grid.

\section{What the executable checks establish}
The finite producer uses outward integer/dyadic intervals, a weighted
binomial matrix-root tail, positive Cholesky pivots and a triangular right
solve. Its reference uses validated polynomial Taylor steps, strict Picard
inclusion and logarithmic recentering; the analytic entrance error is retained.
Every integer observation is evaluated. The complete separate Fraction consumer
recomputes every norm enclosure and the shifted entry from the producer's
$N$ and $z$ operands in independent rational arithmetic, conditional on the
origin and enclosure soundness of those operands. Its entry gates use the
independently reconstructed bounds. The separate metadata comparison checks
interval overlap, rather than containment of every reported endpoint; no
stronger endpoint-authentication claim is made.
For the mathematical enclosure argument, see
\nolinkurl{software_data/premises/finite/proof/PILOT_ENCLOSURE_ROUTE_UNCHANGED.md}
in the support, especially ``A different matrix-root calculation,''
``Validated polynomial Taylor steps,'' ``Non-expansive recentering, with an
explicit error budget,'' and ``Time and observations.'' These explain
inclusion, stepping, preservation of error and complete observation coverage
without requiring the reader to reconstruct the code.

The chart producer uses exact polynomial collection and interval coefficient
recurrences with a proved complex-circle tail. The independent arithmetic
consumer checks real-box coverage, low-order interval bounds and coefficient
assembly. The composition checker verifies entry barriers, positive Euler
domains, scalar polynomial factors, matrix identities, rational margins and the
unchanged final total. The successor chart scripts use explicit exception
guards, retaining their checks under \texttt{python -O}; their mathematical
coefficient and cell payloads agree with the frozen reviewed scripts.
A versioned finite-control successor corrects only its output description:
its tests cover logical faults, wrong-cursor restore, orphan work and locks;
it does not itself compare stopped and uninterrupted runs. The full reviewer
performed that comparison separately on a 256-step prefix and obtained
byte-identical scientific outputs, without testing power-loss durability.
Twelve altered-input composition controls reject, including a wrong
entry time and a signed negative-third-ratio exploit.

These checkers do not prove that arbitrary rehashed operands are true orbit or
Taylor enclosures. Written soundness arguments, correct code, runtime and
hardware remain necessary. Successful execution, file identity and AI agreement
have distinct roles. The support retains mathematical fingerprints separately
from runtime-only metadata and gives quick checking and deeper regeneration
commands. The combined analytic handoff is recorded in
\nolinkurl{software_data/proof/INTEGRATED_PROOF_RECORD.md}, Sections 2--7.
All paths in this section are relative to the support archive.

\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
The scope is the original fixed rectangle, gauge and all integer times
$m\ge128$. The report adds numerical evidence and a consolidated proof account.
A larger box, new block families and changed tolerances require new arguments
and are not consequences of file replay. A useful stronger assurance route is
focused examination or formalization of the analytic soundness/composition
bridge, rather than repetition of the completed large calculations.

\subsection{Research standard, status and verification}
The AI Assisted Mathematical Research Public Release Standard (AIM-R),
version 2.6, editorial edition 2 \cite{AIMR}, is the author's own published
research and verification protocol. It is not an external accreditation.
The accompanying assurance and claim-premise records map the existing
principal assertion to provisional candidate status, its written proof,
numerical evidence and remaining analytic/implementation trust.
No complete formal verification is recorded. The organization/readability
guide \cite{Guide} is applied to this report. A full ChatGPT review of
Revision 3 supplies staged notes, representative reconstructions, all six
readability answers and executed checks. Its positive readability judgment
covers the manuscript together with the directly cited mathematical exposition.
Version 1 carries that evidence through the mapped editorial and reporting-only
corrections, with affected artifact checks; no exact-Version-1 outside
examination is claimed. The exact review identities and findings are retained
in the accompanying support record.

\subsection{AI assistance and actual human assessment}
ChatGPT/Codex (OpenAI) assisted with proof derivation, programming,
verification analysis and drafting. Claude (Anthropic) provided substantive
adversarial review of the first draft; ChatGPT (OpenAI) supplied a readability
assessment and a later full review of Revision 3, including same-code finite
and chart regeneration and selected independent arithmetic, symbolic and
interval checks. The full review used a fresh visible context and disclosed
introductory strategy exposure before its statement attack. These checks do
not constitute a second implementation of the entire orbit. The exact
examination scopes, reviewer qualifications and retained evidence are described
in the support's review and credit records.
No human mathematical examination of this report is recorded.
Robert Barritz selected scope, commissioned checks and retains responsibility
for faithful presentation, release decisions and corrections.

\subsection{Tools and computational resources}
The new engines use Python integer/dyadic intervals and exact rational
arithmetic; inherited comparison data used Arb/FLINT. Numerical producers,
assembly consumers and the analytic proof have separate trust roles.
Same-code regeneration in other environments matched the retained numerical
records; this is reproducibility evidence, not formal verification or a wholly
independent numerical implementation. Source versions, actual commands,
resource settings, measured costs and guarded execution receipts are retained
in the subordinate verification record. No AI-service inference cost is claimed
measured.

\subsection{Reproducibility and supporting material}
The associated software/data record is \suppname.
It contains editable report sources, exact scope and premise ledgers, the
complete compact finite/chart evidence, written numerical soundness arguments,
verifiers and a clean-extraction recipe. The quick route checks compact
certificates; the deeper route regenerates the full finite trace and chart
calculation. Exact SHA256 identities are in its manifest and edition record.
The mathematical source pointers in Sections~\ref{sec:local} and 7 identify
the finite, local and combined proof notes directly. No access to private AI
conversations or an external AI service is required.

\subsection{Reuse and declarations}
Original report text and new code follow CC0 1.0 Universal; cited works and
frozen imported artifacts retain their applicable terms.

\subsection{Corrections}
The author's public research feedback form is
\url{https://tally.so/r/XxVr7O}. Include the report identity and affected
statement or artifact when reporting a possible error.

\end{document}